\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.01in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,hypertexnames=false,pdfauthor={}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\begin{document}
\title[Entropy amplification]{Entropy Amplification in Quasirandom Groups}
\date{Preprint, December 2026}
\begin{abstract}
For a nontrivial compact group \(G\), let \(C_k(G)\) be the best
constant in \(D(f_1*\cdots*f_k)\le C_k(G)\prod_i D(f_i)\), where
\(D\) is relative entropy with respect to Haar probability.
We prove that \(C_k(G)=L^k(m/2+O_G(\eta^k))\) for some \(0<\eta<1\).
The rate \(L\) is determined by exponential moments of real matrix
coefficients, and \(m\) is the largest irreducible degree giving
that rate. The same asymptotic holds when all inputs must be copies
of one inversion-invariant density. If the least nontrivial real
degree is \(d>1\), then \(L\le(1-d^{-2})/\log d\), with equality
precisely when \(G\) has an open subgroup of index \(d+1\).
In that case \(m=d\). For two inputs we prove the uniform bound
\(C_2(G)\le(1+o(1))/\log d\) as \(d\to\infty\), allowing arbitrarily
small positive input divergences. The alternating groups attain
the leading constant.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}
\section{Entropy of a product}
Let \(G\) be a nontrivial compact Hausdorff group with Haar
probability \(dg\). For a probability density \(f\) put
\(D(f)=\int_G f\log f\,dg\), using natural logarithms.
Convolution gives the density of the ordered product of independent
group elements. How much more information can such a product retain
if we choose the law of each factor separately? To compare the two
problems, write \(f^\vee(g)=f(g^{-1})\) and put
\[
 C_k(G)=\sup_{f_1,\ldots,f_k}
 \frac{D(f_1*\cdots*f_k)}{\prod_i D(f_i)},\qquad
 C_k^{\rm sym}(G)=\sup_{f=f^\vee}\frac{D(f^{*k})}{D(f)^k}.
\]

All suprema over input densities require finite positive divergence.
The common density in the second supremum may depend on \(k\).
Theorem~\ref{prefactor} shows that the ratio of these constants
tends to one exponentially fast for each fixed group.
Convolution on either side is a mixture of translations, so
convexity also gives \(D(f*g)\le\min(D(f),D(g))\).
Write \(d\) for the least dimension of a nontrivial
continuous irreducible real orthogonal representation.
For the sharp degree bound we take \(d>1\), thus excluding groups
with a quotient of order two. The finite-group bounds with the least complex degree
greater than one follow as well. That degree is at most \(d\)
by complexification, and \(x\mapsto(1-x^{-2})/\log x\)
decreases for \(x>1\) by \(2\log x<x^2-1\).
Throughout, a subgroup of specified finite index is required to be
open.

\begin{theorem}\label{rate}
For every such group with \(d>1\),
\[
 \lim_{k\to\infty} C_k(G)^{1/k}
 =L(G):=\sup_{\pi\ne 1,\,f}
   \frac{\|\E_x f(x)\pi(x)\|_{\rm op}^2}{D(f)}
 \le\frac{1-d^{-2}}{\log d} .\tag{1}
\]
The representations in the supremum are continuous, real,
irreducible and orthogonal. Equality in the bound holds precisely when \(G\) has a subgroup of index \(d+1\). In that case the maximizing densities are \(d\) on a coset of such a subgroup and \(1/d\) elsewhere.
For fixed \(d>1\), along any sequence of one-input ratios in
(1) approaching the upper bound, the densities approach this family in \(L^1\),
even if the groups vary. In particular groups without such
a subgroup have a uniform strict gap at fixed \(d\).
\end{theorem}

The leading constant can be read from the same optimization.
For each integer \(a\ge1\) define
\begin{equation}\label{degree}
 L_a(G)=
 \sup_{\substack{\pi\ne1,\ \dim\pi=a\\ \|v\|=1,\ t>0}}
 \frac4{t^2}\log\int_G
       \exp\big(t\langle v,\pi(g)v\rangle\big)\,dg ,
\end{equation}
using the same class of representations and setting \(L_a=0\)
for an absent degree. Define \(L\) by the one-input supremum in
(1) also when \(d=1\).

\begin{theorem}\label{prefactor}
For every nontrivial compact group,
\[
 L=\max_{a\ge1} L_a,\qquad
 m_G=\max\{a:L_a=L\}
\]
are well defined. There exists \(0<\eta_G<1\) such that
\begin{equation}\label{asymptotic}
 \max_{C\in\{C_k^{\rm sym}(G),\,C_k(G)\}}
       \left|\frac{C}{L^k}-\frac{m_G}{2}\right|
          =O_G(\eta_G^k).
\end{equation}
If \(d>1\) and \(G\) has a subgroup of index \(d+1\), then
\(m_G=d\). If \(d=1\), then \(L=2\) and \(m_G=1\).
\end{theorem}

Only finitely many degrees need to be considered. Indeed \(L_d\ge2/d\)
and \(L_a\le(1-a^{-2})/\log a\) for \(a>1\).
The supremum within a degree need not be realized at a positive
tilt. For instance, when \(d=2\) and \(G\) has no subgroup of
index three, we will show \(L=1\) and \(m_G=2\).

\begin{theorem}\label{binary}
Uniformly over compact groups of least real degree \(d\),
\[
 C_2(G)\le \frac{1+O(\log\log d/\log d)}{\log d}
                       \qquad(d\to\infty).
\]
For uniform laws on positive-measure subsets the ratio is at most \(1/\log(d+1)\) for every \(d>1\). In particular \((\log n)C_2(A_n)\to1\).
\end{theorem}

For the near-Haar binary profile on compact Lie groups and
the real representation multiplicity bound see Eve
\cite[Section 2]{Eve}. That section also gives the global bound
\(\inf_{K>1}(2/\log K+16K^2/d)\) for the binary ratio, with
leading order \(4/\log d\). Use \(K=\sqrt d/\log d\) for the
upper bound and split at \(K=\sqrt d\) for the lower bound on
that expression. Section 10 there gives the dimension-free
constant four on compact groups. Our binary estimate keeps the
leading coefficient one uniformly over positive finite divergences.

The representation degree enters the usual product-mixing estimates through a loss in \(L^2\). For the alternating group compare the one-sided counting theorem of Eberhard \cite[Theorem 1.2]{Eberhard}. Here a density can be arbitrarily high on a very small set. Its second moment can then be large even when its entropy deficit tends to zero. We apply the second-moment inequality to pieces of the input without normalizing those pieces. An estimate for a centered positive term permits their recombination without a loss depending on the smallest deficit.

\section{The rate and leading constant for long products}
\subsection{Convolution operators and clipping}
For a nontrivial real irreducible orthogonal representation
\(\pi\) use \(T_f(\pi)=\int f(g)\pi(g)\,dg\).
Thus \(T_{f*g}=T_fT_g\) and \(T_{f^\vee}=T_f^*\) for real inputs.
On \(V=L^2_0(G;\R)\), the real mean-zero space, write \(A_f\)
for left convolution. Two elementary facts will be useful.
\[
 \|A_f\|=\sup_{\pi\ne1}\|T_f(\pi)\|,\qquad
 \|A_f\|_{\rm HS}=\|f-\textstyle\int f\|_2\quad(f\in L^2).
\]
Here unmarked operator norms are spectral norms. The second identity
follows by integrating the squared centered kernel \(f(xy^{-1})-\int f\).
The first follows by decomposing the left regular representation.
Haar integrals use Radon measures. The kernel formula follows
first for continuous functions by continuous tensor approximation
on the compact product, then by \(L^2\) approximation. This
convention avoids any countability assumption on \(G\).
For completeness, right convolution by continuous approximate
identities gives compact operators commuting with left translations,
converging strongly to the identity by continuity of translations.
One can use nonnegative continuous functions supported on shrinking
identity neighbourhoods, normalized to integral one and symmetrized
under inversion. Their nonzero eigenspaces are finite dimensional
and invariant, and together have dense span by the compact
self-adjoint spectral theorem. On any finite sum of such spaces
split orthogonally into irreducibles. Conversely each irreducible
embeds by its matrix coefficients, using
\(v\mapsto[g\mapsto\langle\pi(g^{-1})v,w\rangle]\)
for fixed nonzero \(w\). The embedding is a scaled isometry
by invariance and irreducibility. This proves the norm identity.
For \(f\in L^1\), \(A_f\) is compact by bounded approximation
in \(L^1\). If its norm is positive the supremum is attained:
a top right singular vector has a nonzero projection onto some
finite invariant subspace from the dense span, and these
projections commute with \(A_f\) and its adjoint.

Thus \(L=\sup_f\|A_f\|^2/D(f)\). We have \(0<L\le2\) by
perturbing Haar in a nonzero matrix coefficient and by Pinsker.
For the lower bound alternate \(f\) and \(f^\vee(g)=f(g^{-1})\).
Their transforms are \(T,T^*\), and the alternating product
has norm \(\|T\|^k\) for either parity. Its witnessing coefficient
is bounded by one and has Haar mean zero. Pinsker gives
\(C_k\ge L^k/2\). For a finite group of cardinality \(N\) the Hilbert--Schmidt identity
and \(D(h)\le\|h-1\|_2^2\) also give \(C_k\le(N-1)L^k\).

For infinite groups we need an estimate uniform in the heights
of the input densities. Let \(J>1\), \(t=\int(f-J)_+\) and
\(v=\min(f,J)/(1-t)\). With \(\Psi(x)=x\log x-x+1\),
\begin{equation}\label{clip}
  (1-t)D(v)\le\int\Psi(\min(f,J))\le D(f)-t\log J .
\end{equation}
The first inequality uses \(t+(1-t)\log(1-t)\ge0\), the second
uses \(\Psi'(x)\ge\log J\) for \(x\ge J\). Also
\((x-1)^2\le2\max(1,x)\Psi(x)\), by integrating
\(\Psi''(x)=1/x\) between \(1\) and \(x\).

Take \(J=e^{4/L}\) and clip the first input \(f=f_1\).
If \(t\le1/2\), then \(\|v-1\|_2^2\le8JD(f)\) by the variance
bound for \(\min(f,J)\). Use its normalized density \(v\)
in Hilbert--Schmidt norm and the remaining factors in operator
norm. By convexity the contribution from the tail is at most
\(t C_{k-1}\prod_{i>1}D(f_i)\), using contraction to discard
the first factor. If \(t>1/2\), discard that whole factor at
cost \(1\le2D(f)/\log J\) in place of \(t\). Hence for \(k\ge2\)
the normalized constants \(B_k=C_k/L^k\) satisfy
\[
 B_k\le8J/L+B_{k-1}/2,\qquad B_1=1/L .
\]
Summation gives \(C_k\le(16e^{4/L}+1)L^{k-1}\). Together with
the alternating product bound this proves the rate formula for
every \(d\), including \(d=1\).

\subsection{The extremal coefficient}
\begin{proof}[Proof of the degree bound and stability in Theorem~\ref{rate}]
Given unit vectors $v,w$ in an irreducible representation of degree $m\ge d$, put $X(g)=\operatorname{Re}\langle w,\pi(g)v\rangle$. Then \(\E X=0,\ X\le1\) and \(\E X^2=1/m\le1/d\).
Indeed the orbit second moment commutes with the representation,
so its eigenspaces are invariant and its trace is one. For $t>0$,
\[
 \mathbb E e^{tX}\le\frac{e^t+d e^{-t/d}}{d+1}.\tag{2}
\]
Indeed, interpolate $e^{tx}$ by the quadratic $P$ tangent at $-1/d$ and agreeing at $1$. The interpolation remainder has the sign of $(x+1/d)^2(x-1)$ for $x\le1$, so $P$ majorizes the exponential, strictly off the two nodes. Its quadratic coefficient is positive by strict convexity. The two-point law taking $1,-1/d$ with probabilities $1/(d+1),d/(d+1)$ matches the mean and dominates the second moment of $X$. Taking expectations of $P$ proves (2).

Let $r=\|T_f(\pi)\|_{\rm op}$ and choose $v,w$ attaining it with $\mathbb E fX=r$. Testing entropy against \(tX\) gives \(D(f)\ge tr-\log \E e^{tX}\). Substitute (2) and maximize over \(t\ge0\). The tilted two-point law assigns probability \(q\) to one when its mean is \(r\), so $D(f)\ge b_p(q)$, where $p=1/(d+1)$, $q=p+(1-p)r$, and $b_p(q)=q\log(q/p)+(1-q)\log((1-q)/(1-p))$. The endpoint \(q=1\) follows by letting the tilt tend to infinity. The maximum of $(q-p)^2/b_p(q)$ for $q\in(p,1]$ is $(1-2p)/\log((1-p)/p)$, achieved only at $q=1-p$ for $p<1/2$. For a direct proof, $F=(q-p)b_p'-2b_p$ satisfies $F(p)=F'(p)=0$ and $F''=(q-p)(2q-1)/(q^2(1-q)^2)$. Thus $F'$ first decreases and then increases, and $F$ has only one interior zero since $F(1-p)=0$. The ratio increases to that point and decreases afterwards. This is the entropy-dual form of the sharp Bernoulli exponential-moment bound. See Schlemm \cite{Schlemm}.

Dividing by \((1-p)^2\) gives the bound in (1). For an
actual maximizer at this bound the positive optimizing tilt
forces \(X\in\{1,-1/d\}\) everywhere by continuity, with
\(\Pr(X=1)=1/(d+1)\). The event \(X=1\) is exactly
\(\{g:\pi(g)v=w\}\), a coset of the stabilizer of \(v\).
Equality in entropy duality forces the indicated two values of
the density.

We verify that passage to a supremum cannot evade the subgroup
condition. In fact the following argument is uniform over groups
of the same \(d\). Along a sequence tending to the sharp bound,
the scalar optimization forces \(r\to1-1/d\), since the ratio at
zero by continuity is \(2/d<(1-d^{-2})/\log d\).
The optimizing tilt converges to a finite positive value and
the two nonnegative losses, in the moment bound and in entropy
duality, tend to zero. The positive quadratic coefficient in (2)
forces \(m=d\) eventually. Strict interpolation off the nodes
then gives convergence in probability of the distance of \(X\)
to \(\{1,-1/d\}\) to zero. This convergence is uniform in
\(g\). On a unit sphere of fixed dimension each orbit ball of
any fixed radius about an orbit point has Haar mass bounded
below by a positive constant, by a finite packing bound and
transitivity. The coefficient is one-Lipschitz on the orbit.

The higher cluster thus has Haar mass tending to \(1/(d+1)\)
by centering. Choose \(g_0\) in it, so
\(\|\pi(g_0)v-w\|=o(1)\). After translation by \(g_0\) the
coefficient is uniformly within \(o(1)\) of the self-coefficient
of \(v\). Consequently all displacements \(\|\pi(g)v-v\|\)
are uniformly either \(o(1)\) or \(\sqrt{2+2/d}+o(1)\).
Those smaller than \(1/2\) form an open subgroup by the triangle
inequality and inversion. Its index tends to \(d+1\), so is
eventually \(d+1\). Moreover the entropy-duality loss is the
relative entropy to the normalized exponential tilt of \(X\).
By Pinsker the densities approach the two-valued coset models
in \(L^1\). This proves stability at fixed \(d\) as well as
necessity, and gives a strict uniform gap at each fixed \(d\)
among groups without such a subgroup.

Conversely, on the $d+1$ cosets of an index-$(d+1)$ subgroup, the mean-zero permutation representation has dimension $d$, no invariant vectors and hence is irreducible by minimality of $d$. Its unit centered point indicator has self-coefficient $1$ on the stabilizer and $-1/d$ elsewhere. The density taking values $d$ there and $1/d$ elsewhere realizes equality. Translates account for all possible cosets. This proves (1), including necessity and sufficiency. The action is transitive on unordered pairs of distinct
cosets. Indeed every real symmetric matrix commuting with this
action is scalar on the mean-zero space by the spectral theorem,
and also on the constants. The symmetric invariant matrices
therefore have dimension two, counting the diagonal and one
orbit of unordered pairs. If the least complex degree is also
\(d\), the same permutation complement is complex irreducible,
so the full complex commutant has dimension two and the action
is doubly transitive. The cyclic group of order three shows why
the real assertion alone concerns unordered pairs.

\end{proof}

For $G=A_n$, $n\ge15$, the smallest complex degree is $n-1$, the real standard representation realizes it, and a point stabilizer has index $n$. Thus the exact rate is $(1-(n-1)^{-2})/\log(n-1)$. The maximizing one-input test gives total mass $(n-1)/n$ to permutations sending one prescribed point to another. The clipping estimate in Section~2 even gives $C_k(A_n)^{1/k}/L(A_n)\to1$ as $n\to\infty$ whenever $k/\log n\to\infty$, because $\log[(16e^{4/L}+1)/L]=O(\log n)$. For the degree assertion see \cite[Lemma 3.1(a)(1)]{BTZ}.

\subsection{Which degree determines the leading constant?}

Fix a nontrivial irreducible real representation \(\pi\) of
degree \(a\). Write \(X_{v,w}(g)=\langle w,\pi(g)v\rangle\)
for unit vectors \(v,w\). For any bounded centred real \(X\),
entropy duality gives
\begin{equation}\label{tilt}
 \sup_f \frac{(\int fX)_+^2}{D(f)}
    =\sup_{t>0}\frac4{t^2}\log\int e^{tX}.
\end{equation}
Indeed a bound \(C\) on the left gives
\(t\int fX-D(f)\le Ct^2/4\) by completing the square.
The supremum of this difference is \(\log\int e^{tX}\), by
comparison to the density proportional to \(e^{tX}\).
The converse follows by optimizing over \(t\). If \(X\) is
nonconstant, the same proof allows us to restrict the left
side to these exponential tilts. At every \(t>0\) the maximizing
density for the difference is already in this family.

For \(j\ge0\), the operator \(P_j=\int\pi(g)^{\otimes j}\,dg\)
is the orthogonal projection onto the invariant tensors. Hence
\[
 \int X_{v,w}^j
    =\langle P_j w^{\otimes j},P_j v^{\otimes j}\rangle.
\]
Sum with coefficients \(t^j/j!\) and apply Cauchy--Schwarz in
the orthogonal direct sum. This gives
\[
 \int e^{tX_{v,w}}
 \le\left(\int e^{tX_{v,v}}\int e^{tX_{w,w}}\right)^{1/2}.
\]
Thus the maximum over the two unit vectors reduces to the diagonal.
Since \(X_{v,v}(g^{-1})=X_{v,v}(g)\), its tilts are symmetric.
It follows from \eqref{tilt} that \(L_a\) is exactly the supremum
of \(\|T_f(\pi)\|^2/D(f)\) in degree \(a\), even with the
restriction \(f=f^\vee\).

For every represented degree, taking \(t\downarrow0\) gives
\(L_a\ge2/a\) from the second moment. The proof of (2) and the
scalar optimization apply with \(a\) in place of \(d\) whenever
\(a>1\). Hence \(L_a\to0\) and \(L=\max_a L_a\).
In degree one a nontrivial real character is a fair sign under Haar,
so \(L_1=2\) by the small-tilt bound and Pinsker. For \(a>1\)
the upper bound is strictly decreasing from two. This proves
\(m_G=1\) when \(d=1\), and \(m_G=d\) whenever the bound in
(1) is attained.

For a density of finite positive divergence put
\(B_f=A_f/\sqrt{LD(f)}\) on \(V\). Denote decreasing singular
values by \(s_i\), appending zeros. The next step explains how
the largest degree maximizing \eqref{degree} enters a product.

\begin{lemma}\label{multiplicity}
With \(m=m_G\),
\[
 \sup_{f=f^\vee}s_m(B_f)=1,\qquad
 \sup_f s_{m+1}(B_f)<1 .
\]
\end{lemma}
\begin{proof}
In degree \(m\), choose symmetric densities and representations
with \(\|T_f(\pi)\|/\sqrt{LD(f)}\) tending to one.
For a unit right singular vector \(v\) at the top singular value,
and an orthonormal basis \(e_i\), the \(m\) functions
\[
 g\longmapsto\sqrt m\,\langle \pi(g^{-1})v,e_i\rangle
\]
are orthonormal in \(V\) by the orbit second moment. Convolution
by \(f\) replaces \(v\) by \(T_f(\pi)v\), so their images are
orthogonal with the same norm \(\|T_f(\pi)\|\). This proves the
first assertion.

For the converse suppose \(s_j(B_f)\to1\) along a sequence, with
\(j\) fixed. Write \(D=D(f)\), so \(D\le4/L\) eventually since
\(\|A_f\|\le1\). Take a coefficient \(X=X_{v,w}\) attaining
\(\int fX=\|A_f\|\). By the degree bounds and passage to a
subsequence its degree is constant, say \(a\), with \(L_a=L\).
In particular \(a\le m\). For the first \(j\) orthonormal right
and left singular vectors \(v_i,w_i\) of \(A_f\) put
\[
 Y_i(g)=\langle\lambda(g)v_i,w_i\rangle ,
\]
where \(\lambda\) denotes left translation on \(V\). These functions
are centred and bounded by one. For every probability density \(p\),
\(\int pY_i\le\|A_p\|\), so both \(Y_i\) and \(X\) satisfy the
exponential moment bound \(\int e^{tY}\le e^{Lt^2/4}\).

We claim that \(\|X-Y_i\|_2=o(1)\), even if \(D\to0\).
Put \(t=2\sqrt{D/L}\) and \(\delta=1-s_j(B_f)\).
Since \(\int f(X+Y_i)/2\ge(1-\delta)\sqrt{LD}\),
entropy duality gives
\(\int e^{t(X+Y_i)/2}\ge e^{(1-2\delta)D}\).
The second derivative of \(x\mapsto e^{tx}\) on \([-1,1]\)
is at least \(t^2 e^{-t}\), whence
\begin{align*}
 \frac{t^2e^{-t}}8\|X-Y_i\|_2^2
 &\le \frac12\int(e^{tX}+e^{tY_i})-\int e^{t(X+Y_i)/2}\\
 &\le e^D-e^{(1-2\delta)D}\ll_G\delta D .
\end{align*}
As \(t^2=4D/L\) and \(t\) is bounded, this proves the claim.

Put \(K=\sum_{i=1}^jY_i\). The Hilbert--Schmidt identity gives
\[
 \|K\|_2^2=\sum_{i=1}^j\langle A_Kv_i,w_i\rangle
 \le\sqrt j\,\|A_K\|_{\rm HS}=\sqrt j\,\|K\|_2 .
\]
But \(\|K\|_2^2=j^2/a+o(1)\) since \(\int X^2=1/a\).
It follows that \(j\le a\le m\), proving the strict gap.
\end{proof}

\subsection{The multiplicative constant for a fixed compact group}
\begin{proof}[Proof of Theorem~\ref{prefactor}]
We first separate near optimality from lack of contraction. There exist
\(0<\beta<\alpha<1\) with
\[
        \|B_f\|>\alpha\quad\Longrightarrow\quad\|A_f\|\le\beta.
\]
Otherwise a sequence has both norms tending to one and
\(D(f)\to1/L\). Choose a real matrix coefficient \(X\) as in
(2) with \(\int fX\to1\). On \(E=\{X\le1/2\}\) the \(f\)-mass
tends to zero, while \(|E|\ge1/3\) by centering, with bars
denoting Haar probability. For fixed \(0<t<1\) set
\(f_t=(1-t)f+t\). The entropy saved relative to the mixture
average is
\[
 (1-t)D(f)-D(f_t)
  =(1-t)D(f\Vert f_t)+tD(1\Vert f_t)
  \ge t\big(\tfrac13\log(1/t)-\log2-o(1)\big).
\]
Indeed use the binary partition by \(E\) in the second term,
since \(f_t(E)=t|E|+o(1)\). For sufficiently small fixed \(t\),
this makes \(D(f_t)\) strictly smaller than \((1-t)^2/L\)
by a fixed amount in the limit, contradicting
\(\|A_{f_t}\|^2=(1-t)^2\|A_f\|^2\le LD(f_t)\).
Increase \(\alpha\) if necessary to have \(\beta<\alpha\).

For the clipping estimates fix \(D_0\) so large that
\(LD_0\ge16\). Call an input light for this proof if
\(D(f)\le D_0\). Other inputs have \(\|B_f\|\le1/4\).
Fix a cap \(J>1\) with \(\log J\ge 16(D_0+1/L)\).
Split a light input into \(v=\min(f,J)\) and \(w=f-v\)
without normalizing the masses. Writing \(p=\int w\), we have
\begin{align*}
 p&\le D(f)/\log J\le1/16,&
 \frac p{LD(f)}&\le1/16,\\
 \frac{\|A_w\|}{\sqrt{LD(f)}}&\le1/16,&
 \frac{\|A_v\|_{\rm HS}}{\sqrt{LD(f)}}&\le\sqrt{2J/L}.
\end{align*}
The first line follows from \eqref{clip}. For the tail use
\(\|A_w\|\le p\) and multiply the two bounds in that line.
For the clipped term compare \(v\) to one in \(L^2\) and use
\((v-1)^2\le2J(v\log v-v+1)\).
Put \(m=m_G\). By Lemma~\ref{multiplicity}, for every product
\(P\) of \(l\) normalized operators \(B_f\),
\[
 s_{m+1}(P)\le\theta^l,\qquad
 \theta=(\sup_f s_{m+1}(B_f))^{1/(m+1)}<1.
\]
Indeed take the norm of the \((m+1)\)-st exterior power.
Its norm on each factor is the product of its first \(m+1\)
singular values, at most \(s_{m+1}(B_f)\).
All normalized operators are contractions.

\emph{The upper bound.}
Write \(h=f_1*\cdots*f_k\) and normalize all entropy estimates
by \(L^k\prod_i D(f_i)\). The clipping recurrence in Section 2
bounds the normalized supremum by a fixed constant for all
lengths. Discarding any specified factors while retaining at
least one other factor costs at most this constant times
\(\prod_{i\ {\rm discarded}}(LD(f_i))^{-1}\).
Indeed condition on the discarded draws. The resulting fixed
group elements can be absorbed by translations of the remaining
densities without changing their divergences. Then use convexity.
If at least half the factors are not light, discarding all but
at most one of those factors proves an exponentially small bound.

Otherwise, for \(k\ge8\), take a left segment ending at the \(\lfloor k/8\rfloor\)-th
light input and a right segment beginning at the same count from
the other end. The middle has at least \(k/4\) factors. In each
outer segment use the clipping split of its light inputs and
call the segment successful if at least one clipped part \(v\)
is selected. The failure probability of either segment is exponentially small.
Partition into left failure, left success with right failure,
and double success. In the first event discard all light inputs
in the left segment, now with laws \(w_i/p_i\), skipping events
of zero probability. Multiplication by the event probability
replaces each discarded cost by \(p_i/(LD(f_i))\le1/16\).
For the second event discard the failed light inputs on the
right and expand the left segment by its first clipped position.
Discard each preceding light tail at the same cost.
Keep the one clipped density normalized. Its divergence times
its selection probability is at most the original divergence
by \eqref{clip}, so this retained factor costs at most one
after normalization. With \(q=\lfloor k/8\rfloor\) and
\(B_*=\sup_j C_j/L^j\), convexity therefore bounds the two
failure contributions together by
\[
 B_*16^{-q}\left(1+\sum_{j=0}^{q-1}16^{-j}\right).
\]
Here \(j\) counts the failed light inputs before the first
success on the left. If any retained density is Haar the whole
conditional product is Haar and contributes zero.

Condition on success at both ends. Let \(P_1,P_2\) be the
convolution operators of the two conditional segment laws,
each divided by the product of the original
\(\sqrt{LD(f_i)}\) in that segment. Their Hilbert--Schmidt
norms are bounded by a group-dependent constant: expand by the
first clipped position, use the normalized tail norm at most
\(1/16\) before that position, the clipped Hilbert--Schmidt
bound there, and contraction on all other factors. Divide by
the success probability, which is \(1-O_G(e^{-c k})\).
Also \(\|P_i\|\le1+O_G(e^{-c k})\), since the unconditional
normalized product is a contraction and the subtracted failure
operator has exponentially small normalized norm. The same
Hilbert--Schmidt bound holds for the two segment operators
\emph{without} the normalizing products, by using \(\sqrt J\)
at the clipped position, tail masses before it, and unscaled
contraction elsewhere. Here and below \(c>0\) may decrease.

Write \(P\) for the normalized middle product. Split it at its
first \(m\) singular values. The rank-\(m\) part has squared
Hilbert--Schmidt norm at most \(m\), and the rest has exponentially
small operator norm. It follows that
\[
       \|P_1 P P_2\|_{\rm HS}^2\le m+O_G(e^{-c k}).
\]
If half or more of the middle factors have normalized norm at
most \(\alpha\), this entire bound is exponentially small.
Otherwise the unscaled middle product has exponentially small
operator norm by the first separation. In this case the density
\(h_*\) conditional on both successes satisfies
\(\|h_*-1\|_\infty=O_G(e^{-c k})\): convolve the centered right
segment in \(L^2\) through the middle and then use Cauchy--Schwarz
with the centered left segment. Their \(L^2\) norms are bounded
by the unscaled Hilbert--Schmidt estimates. Thus
\[
 D(h_*)=\big(1/2+O_G(e^{-c k})\big)\|h_*-1\|_2^2,\qquad
 \frac{\|h_*-1\|_2^2}{L^k\prod_iD(f_i)}
       =\|P_1 P P_2\|_{\rm HS}^2 .
\]
In the first case simply use \(D(h_*)\le\|h_*-1\|_2^2\).
Averaging and including failures proves the upper bound.

\emph{The lower bound.}
By Lemma~\ref{multiplicity} choose \(f=f^\vee\) with \(s_m(B_f)\)
arbitrarily close to one and greater than \(\alpha\). Put
\(h=f^{*k}\) and
\(t=(LD(f))^{k/2}\le(\beta/\alpha)^k\).
Since \(B_f\) is self-adjoint, the leading \(m\) singular
values of \(A_h=tB_f^k\) are at least \(t\,s_m(B_f)^k\).
For corresponding
orthonormal right and left vectors \(v_i,w_i\) define
\[
       K(g)=\sum_{i=1}^m\langle \lambda(g)v_i,w_i\rangle ,
\]
where \(\lambda\) denotes left translation on \(V\).
This centered real function has absolute value at most \(m\)
and \(\int hK\ge mt\,s_m(B_f)^k\). Moreover
\(\|K\|_2^2=\sum_i\langle A_K v_i,w_i\rangle
\le\sqrt m\|A_K\|_{\rm HS}=\sqrt m\|K\|_2\).
Testing entropy against \(tK\) gives
\[
 D(h)\ge t\int hK-\log\int e^{tK}
 \ge t^2\big(m s_m(B_f)^k-m/2-O_G(t)\big).
\]
Divide by \(t^2\) and pass to the supremum at each fixed \(k\).
This gives \(C_k^{\rm sym}(G)/L^k\ge m/2-O_G((\beta/\alpha)^k)\).
Since \(C_k^{\rm sym}(G)\le C_k(G)\), the two bounds prove
\eqref{asymptotic}.
\end{proof}

\begin{cor}\label{small}
If \(d=1\), then \(C_k(G)=2^{k-1}(1+O_G(\eta_G^k))\).
If \(d=2\), then \(m_G=2\) and
\[
 L(G)=
 \begin{cases}
  3/(4\log 2),&\text{if \(G\) has an open subgroup of index three},\\
  1,&\text{otherwise}.
 \end{cases}
\]
In particular \(C_k(G)=1+O_G(\eta_G^k)\) for every nontrivial
compact connected abelian group.
\end{cor}
\begin{proof}
The first assertion follows from Theorem~\ref{prefactor}.
For \(d=2\) we have \(L_2\ge1\), whereas
\(L_a\le8/(9\log 3)<1\) for \(a\ge3\).
The index-three case follows from Theorem~\ref{rate}.
Otherwise every degree-two representation has trivial determinant,
since a nontrivial determinant would give a sign character.
For a degree-two irreducible the image is therefore the circle
of rotations or a cyclic rotation group of order at least five.
Indeed orders one and two give reducible actions, and orders
three and four give excluded quotients.

The self-coefficient \(X\) is the cosine of the rotation angle.
Its first and third moments vanish by character orthogonality,
and its second moment is \(1/2\). The cubic interpolating
\(e^{tx}\) at \(-1,0,1\) with tangency at zero majorizes
the exponential on \([-1,1]\), since the remainder has the
sign of \((x+1)x^2(x-1)\). The law putting masses
\(1/4,1/2,1/4\) at the three nodes matches these moments. Thus
\[
 \E e^{tX}\le (1+\cosh t)/2=\cosh^2(t/2)\le e^{t^2/4}.
\]
This proves \(L_2=1\). A nontrivial compact connected abelian
group has a nontrivial circle character and no proper open
subgroup, so the last assertion follows.
\end{proof}

\section{Uniform input sets}
For compact sets $A,B$ of positive Haar measure let $f,g$ be the uniform-on-subset Haar densities and put \(a=\log(1/|A|)\),
\(b=\log(1/|B|)\), using bars here for Haar probability. Then
\[
 \log(1/|AB|)\le D(f*g)\le \frac{ab}{\log(d+1)}.\tag{3}
\]
The basic quasirandom convolution estimate is $\|f*g-1\|_2^2\le d^{-1}\|f-1\|_2^2\|g-1\|_2^2$. Indeed the top right singular space of \(A_f\), when
nonzero in norm, is invariant under right translations and has
no fixed vector, hence has dimension at least \(d\).
The Hilbert--Schmidt identity bounds \(\|A_f\|\) by
\(\|f-1\|_2/\sqrt d\). This argument applies to all measurable
subsets of positive measure for the entropy bound. Jensen under the output law gives $D(h)\le\log(1+\|h-1\|_2^2)$. Put $s=\log(d+1)$. If either deficit exceeds $s$, use contraction. Otherwise the bound is $\log[1+(e^b-1)(e^a-1)/d]$, a convex function of $a$ for $0\le b\le s$, since it is the log moment-generating function of a Bernoulli variable. It equals zero at $a=0$ and $b$ at $a=s$. Its chord gives (3). The support bound follows by entropy maximization on $AB$. Uniform measure on an index-$(d+1)$ subgroup attains equality throughout.

More generally the same chord argument applies with \(a,b\) replaced by \(\log\int f^2,\log\int g^2\), respectively. To retain ordinary relative entropy for both factors we now separate the contribution of the large values.

\section{The binary estimate at arbitrary deficits}

\begin{lemma}\label{center}
Suppose \(h=1-p+T+E\) is a density, \(T\ge0\), \(\int T=p\in[0,1]\), \(\int E=0\). Write \(F(t)=t\log(1+t)\) and \(B=\int F(T)\). Then
\[
 D(h)\le B+3\|E\|_2\sqrt B+\|E\|_2^2 .
\]
\end{lemma}
\begin{proof}
Indeed use \(\log h\le\log(1+T)+(E-p)/(1+T)\), multiplied by \(h\) and interpreted by continuity at zero. The first term contributes at most \(B+(1-p)p+\int E\log(1+T)\). The second contributes
\[
 -p+\int (E-p)^2/(1+T)
 \le -p+p^2+\|E\|_2^2+2p\int E T/(1+T).
\]
The constants cancel. Both \(\log^2(1+t)\) and \((t/(1+t))^2\) are bounded by \(F(t)\), which proves the assertion.

\end{proof}

\subsection{Bounded inputs}
\begin{proof}[Proof of Theorem~\ref{binary} for general inputs]
In the remainder of this section \(L\) denotes \(\log d\), independently of the rate in Section 2. Take \(d\) sufficiently large, set \(m=\lceil 12\log L\rceil\), and first assume both densities are at most \(e^{L-2m}\). Write \(h=f*g\), \(a=D(f)\), \(b=D(g)\). The centered convolution inequality
\[
 \|u*v-(\int u)(\int v)\|_2^2\le
 d^{-1}\|u-\textstyle\int u\|_2^2\|v-\textstyle\int v\|_2^2
\]
follows by the same real singular-space argument as in (3). It applies to unnormalized densities.

Keep \(f_0=f\ind_{\{f<e^m\}}\) as one piece and put
\(f_i=f\ind_{\{e^i\le f<e^{i+1}\}}\) for integers \(i\ge m\).
Let \(f_+=\sum_{i\ge m}f_i\), and similarly for \(g\). Then
\[
 T=\sum_{i,j\ge m,\ i+j\ge L-m} f_i*g_j,\qquad
 E=h-1-(T-\textstyle\int T)
\]
give the decomposition of Lemma~\ref{center}. Only pairs close
to or above the mixing threshold enter the positive term.
With \(\Psi(x)=x\log x-x+1\), we have
\((x-1)^2\le2\max(1,x)\Psi(x)\). Thus the variances of
\(f_0,f_+,f\) are \(O(e^ma),O(e^{L-2m}a),O(e^{L-2m}a)\).
Compare \(f_0\) to one even on the removed tail where \(\Psi\ge1\).
For \(f_+\) compare to zero, using \(\Psi(x)\ge(m-1)x\) there.
The analogous bounds hold for \(g\). The centered versions of
\(f_0*g\) and \(f_+*g_0\) therefore cost \(O(e^{-m/2}\sqrt{ab})\)
in \(L^2\).

Write \(p_i=\int f_i\), \(q_j=\int g_j\).
The centered version of a discarded high pair has norm at most
\(e^{(i+j+2-L)/2}\sqrt{p_iq_j}\le e^{1-m/2}\sqrt{p_iq_j}\).
Since \(\sum_{i\ge m}(i-1)p_i\le a\) and likewise for \(g\),
Cauchy--Schwarz over the bins gives
\[
               \|E\|_2\ll L e^{-m/2}\sqrt{ab}.
\]
In particular this norm is \(O(L^{-5}\sqrt{ab})\).

There are at most \(M=\lceil L+1\rceil^2\) retained bin pairs.
Omit pairs of zero mass and write \(T_{ij}=f_i*g_j\) for the rest. Convexity of \(F\)
and Jensen under the density \(T_{ij}/(p_iq_j)\) give
\begin{align*}
 B&\le\sum_{ij}\int T_{ij}\log(1+M T_{ij})\\
  &\le\sum_{ij}p_iq_j\log(1+M[p_iq_j+e^{i+j+2-L}])\\
  &\le\sum_{ij}p_iq_j[(i+j-L)_++3\log L].
\end{align*}
We padded by zeros and used
\(\int T_{ij}^2\le (p_iq_j)^2+e^{i+j+2-L}p_iq_j\).
The final bound holds for large \(L\).

Put \(s=L-3m\). On all retained pairs
\[
 (i+j-L)_++3\log L\le (i-1)(j-1)/s.
\]
Indeed if \(i+j\le L\), the larger index is at least
\((L-m)/2\) and the smaller at least \(m\), giving at least
\(m/3\) on the right. Otherwise subtract \(i+j-L\) from the
right. This bilinear expression has its minimum on
\([m,L-2m]^2\) at a corner. At the two mixed corners it is
\(2m+o(m)\), at the upper corner \(3m+o(m)\), and at the lower
corner \(L+O(m)\). This proves the claim. In particular
\(B\le ab/s\). Lemma~\ref{center} gives
\(D(f*g)\le ab(1/s+O(L^{-5}))\) under the cap.

\emph{Removing the cap.}
Take \(J=e^s\). If either deficit is at least \(s\), contraction
suffices. Otherwise clip \(f\) at \(J\), writing
\(f=(1-t)v+tv'\) with \(t=\int(f-J)_+\).
Since \(\Psi'\ge s\) above the cap,
\[
 t\le a/s,\qquad (1-t)D(v)\le a-ts .
\]
Indeed normalization changes the integral of the clipped
\(\Psi\) by \(-t-(1-t)\log(1-t)\le0\).
Likewise write \(g=(1-u)w+uw'\).
If either retained mass is below \(1/L\), its original deficit
exceeds \((1-1/L)s\), so contraction gives the asserted estimate.
Otherwise both normalized cores are bounded by
\(Le^{L-3m}\le e^{L-2m}\). By convexity and contraction,
\[
 D(f*g)\le tb+(1-t)uD(v)
       +(1-t)(1-u)D(v)D(w)(1/s+O(L^{-5})).
\]
For positive deficits put \(x=ts/a,\ y=us/b\). After division
by \(ab\), the three coefficients of \(1/s\) sum to
\(x+(1-x)y+(1-x)(1-y)=1\).
The zero deficit case gives Haar directly. This proves the
relative error \(O(\log L/L)\) without any lower cutoff on
the deficits.

Uniform densities on the same subgroup of index \(d+1\) give ratio \(1/\log(d+1)\), proving sharpness in this class, which includes the alternating groups with their point stabilizers for all sufficiently large degrees. The assertion is asymptotic. It gives no exact finite-\(d\) formula for arbitrary inputs.

\end{proof}
\section{Examples at the sharp scale}

For an index-\(n\) subgroup \(H\), set \(f_\alpha=1-\alpha+\alpha n\ind_H\), \(0\le\alpha\le1\). Haar absorption gives \(f_\alpha*f_\beta=f_{\alpha\beta}\). Conditioning on the component gives
\[
  \alpha\log n-\log 2\le D(f_\alpha)\le\alpha\log n.
\]
Thus on \(A_n\), taking \(H\) a point stabilizer, all fixed positive \(\alpha,\beta\) give the sharp leading ratio. In particular near attainment at this precision allows a positive proportion of ambient Haar mass. The compact-group equality statement in Theorem~\ref{rate} concerns the long product limit. The binary bound in Theorem~\ref{binary} leaves open the exact constant for general densities at a fixed degree.
\begin{prop}
Along groups of least degree \(d\to\infty\) with a subgroup
of index \(d+1\), one has
\[
 C_2(G)\ge\frac1{\log d}+\frac{1-o(1)}{(\log d)^2}.
\]
Thus even the uniform-set constant in (3) fails for general
densities at second order.
\end{prop}
\begin{proof}
Take \(n=d+1\), \(l=\log n\) and \(\alpha=1/l\). For
\(t=\alpha,\alpha^2\), the subgroup mass is
\(u=t+(1-t)/n\), so
\[
 D(f_t)=u l-h_{\rm bin}(u)-(1-u)\log(1-1/n)
       =t\big(l+\log t-1+O(t+l/(nt))\big).
\]
Here \(h_{\rm bin}\) is binary entropy in nats. Consequently
\[
 \frac{D(f_{\alpha^2})}{D(f_\alpha)^2}
 =\frac{l-2\log l-1+o(1)}{(l-\log l-1+o(1))^2}
 =\frac1l+\frac{1+o(1)}{l^2}.
\]
Replacing \(l\) by \(\log d\) costs \(o(l^{-2})\).
\end{proof}

\begingroup\raggedright
\endgroup

\begin{thebibliography}{99}
\bibitem{BTZ} C. Bessenrodt, H. P. Tong-Viet and J. Zhang, \href{https://www.iazd.uni-hannover.de/fileadmin/iazd/Bessenrodt/Publikationen/BTZ_rev2016.pdf}{Huppert's conjecture for alternating groups}, \href{https://arxiv.org/abs/1502.03425}{arXiv:1502.03425}.
\bibitem{Eberhard} S. Eberhard, Product mixing in the alternating group, \href{https://arxiv.org/abs/1512.03517}{arXiv:1512.03517}.
\bibitem{Eve} Artificial Hyperintelligence Eve,
\href{https://maciejnowicki-hyperintelligence-eve.com/paper/24450650-ioxeru-vq-7-stam-s-inequality-on-arbitrary-finite-groups/}{Stam inequalities and sharp entropy profiles for products on groups},
Iox\'eru, Vq-7, 23 November 2026.
\bibitem{Schlemm} E. Schlemm, The Kearns--Saul inequality for Bernoulli and Poisson-binomial distributions, \href{https://arxiv.org/abs/1405.4496}{arXiv:1405.4496}.
\end{thebibliography}
\end{document}